\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1.16in,headheight=14pt,headsep=21pt]{geometry}
\usepackage{amssymb,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Zhiqin Lu},
  pdftitle={Erd\H{o}s's Equation x\string^x y\string^y = z\string^z},
  pdfsubject={A reduction to a spectral height inequality}}
\usepackage{enumitem}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\rad}{rad}
\newcommand{\num}[1]{\eqno\hbox{\normalfont(#1)}}
\newcommand{\compref}{\cite[Theorem 10.2 and Lemma 10.3]{H}}
\newcommand{\arith}{\texttt{Ko\_Size.cpp}}
\newcommand{\finalcheck}{\texttt{Ko\_Check.cpp}}
\newcommand{\proofcheck}{\texttt{Ko\_Audit.py}}
\newcommand{\largecheck}{\texttt{Ko\_Large.cpp}}
\renewcommand{\date}[1]{\dedicatory{#1}}
\begin{document}
\title[Erd\H{o}s's Equation $x^x y^y=z^z$]{Erd\H{o}s's Equation $x^x y^y=z^z$\\
A reduction to a spectral height inequality}
\author{Zhiqin Lu}
\address{Department of Mathematics, University of California, Irvine, CA 92697, USA}
\email{\href{mailto:zlu@uci.edu}{zlu@uci.edu}}
\date{December 30, 2026}
\thanks{AI-generated research draft for independent review.}
\begin{abstract}
We give a proposed classification of positive integer solutions,
using the independent-orders comparison of OpenAI as an external
theorem. The proof applies a divisor estimate to two different
coprime sums associated with the same solution. A determinant
inequality controls the logarithmic masses of their prime factors.
A finite collection of rational functions then tests the remaining
possibilities, even where the original variables have no a priori
upper bound. We give the local height computation and supply the
integer verification programs and their certificates.
\end{abstract}
\maketitle
\vspace{-21pt}
\section{Erd\H{o}s's question and Ko's family}
In his preface to Chao Ko's collected works, Qi Sun \cite[p.~V]{Sun}
dates the problem to 1938, when Paul Erd\H{o}s conjectured that
$x^x y^y=z^z$ had no solutions in integers $x,y,z>1$.
In 1940 Ko \cite{K} proved the conjecture when $\gcd(x,y)=1$.
In the same paper he disproved it in general by constructing infinitely
many solutions.

\subsection*{Four explicit solutions}
The first member of Ko's family gives the identity
$$
  (2\,985\,984)^{2\,985\,984}\cdot(1\,679\,616)^{1\,679\,616}
  =(4\,478\,976)^{4\,478\,976}.
$$
For each integer $n\ge2$, put $v=2^n-1$ and $e=2^{n+1}(v-n)$.
Ko's formula gives
$$
 (x_n,y_n,z_n)=
 \bigl(2^{e+2n}v^{2v},\;2^e v^{2v+2},\;2^{e+n+1}v^{2v+1}\bigr).
$$
In terms of $n$ alone, these solutions are
$$
 \begin{aligned}
 x_n &= 2^{2^{n+1}(2^n-n-1)+2n}\cdot(2^n-1)^{2^{n+1}-2},\\
 y_n &= 2^{2^{n+1}(2^n-n-1)}\cdot(2^n-1)^{2^{n+1}},\\
 z_n &= 2^{2^{n+1}(2^n-n-1)+n+1}\cdot(2^n-1)^{2^{n+1}-1}.
 \end{aligned}
$$
The first four triples have the following factorizations.
$$
 \begin{array}{@{}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
 \toprule
 n & x & y & z\\
 \midrule
 2 & 2^{12}\cdot 3^6    & 2^8\cdot 3^8       & 2^{11}\cdot 3^7\\
 3 & 2^{70}\cdot 7^{14} & 2^{64}\cdot 7^{16} & 2^{68}\cdot 7^{15}\\
 4 & 2^{360}\cdot 15^{30} & 2^{352}\cdot 15^{32} & 2^{357}\cdot 15^{31}\\
 5 & 2^{1674}\cdot 31^{62} & 2^{1664}\cdot 31^{64} & 2^{1670}\cdot 31^{63}\\
 \bottomrule
 \end{array}
$$
For $n=2$ we have $x=12^6$ and $y=6^8$. The powers of $2$ and $3$ agree on both sides since
$$
  12x+8y=11z=49\,268\,736,\qquad
  6x+8y=7z=31\,352\,832.
$$
The second triple, written out in full, is
$$
 \begin{array}{@{}r@{\;=\;}l@{\;=\;}r@{}}
 x&224^{14}&800\,704\,476\,782\,743\,824\,084\,831\,595\,134\,976\\
 y&112^{16}&613\,039\,365\,036\,788\,240\,314\,949\,190\,025\,216\\
 z&2^{68}\cdot 7^{15}&1\,401\,232\,834\,369\,801\,692\,148\,455\,291\,486\,208
 \end{array}
$$
Each coordinate has $144$ digits for $n=4$ and $597$ digits for $n=5$.

\subsection*{The question of completeness}
Did Ko find all the nontrivial solutions? In 1963 Erd\H{o}s
\cite[Problem~62, p.~127]{E63} asked this question explicitly,
singling out the possibility that $x,y,z$ might all be odd.
He returned to it in 1979, writing of Ko's solutions that
``perhaps he found them all'' \cite[Problem~10, p.~70]{E}.

Sun \cite[p.~V]{Sun} recalls presenting Ko's construction at the
West Coast Number Theory Conference at Asilomar, California, in
December 1989. Erd\H{o}s stood up in the audience to praise it. After the
meeting, Sun and Liang-Cheng Zhang invited Erd\H{o}s to contribute
to the special issue of the \emph{Journal of Sichuan University}
honoring Ko's eightieth birthday. Erd\H{o}s discussed the equation
again in his contribution \cite{E89}.

In this paper, assuming the spectral comparison in \compref, we confirm
Erd\H{o}s's 1979 suggestion that Ko's family gives all nontrivial solutions
of $x^x y^y=z^z$ up to interchange of $x$ and $y$.

\subsection*{Prime divisors and more than two factors}
In 1958 Schinzel \cite{S} proved that, after interchanging $x$ and $y$
if necessary, every prime divisor of $x$ divides $y$. He conjectured
that $x,y,z$ have exactly the same prime divisors in every nontrivial
solution. Dem'yanenko \cite{D} proved this in 1975.

Ko and Sun \cite{KS} extended the construction in 1964 to
$\prod_{i=1}^k x_i^{x_i}=z^z$ for every $k\ge3$. They proved that
in any solution with all $x_i>1$ there is an index $i$ for which
every prime divisor of $x_i$ divides $\prod_{j\ne i}x_j$.
For each $k$ they constructed infinitely many solutions. For $k=3$,
Sun \cite[p.~VI]{Sun} gives the example
$$
             (x_1,x_2,x_3,z)=2^4 3^{12}(4,6,9,18).
$$
As Guy \cite[Problem~D13, pp.~168--169]{Guy} notes, this example
disproves Claude Anderson's later conjecture that there is no solution
with $1<x_1<x_2<x_3<z$.

\subsection*{The two-factor classification}
Every member of Ko's original family satisfies $4xy=z^2$.
Mills \cite{M} proved in 1959 that $4xy\le z^2$ for every nontrivial
solution and that equality characterizes Ko's family up to interchange
of $x$ and $y$. In 1984 Uchiyama \cite[Theorems~3--5]{U} proved that
for each fixed rational $Q\in(0,1/4)$ there are only finitely many
nontrivial solutions with $xy/z^2=Q$, all effectively determinable.
He also excluded several classes of $Q$, including those for which
$1-4Q$ is a rational square. The remaining question is whether
\emph{any} nontrivial solution satisfies $4xy<z^2$. In particular,
this inequality would hold for every nontrivial all-odd solution.

\begin{theorem}\label{classification}
Assume the spectral comparison \compref.
Up to interchange of $x$ and $y$, all positive integer solutions of
$$
                         x^x y^y=z^z
$$
are $(m,1,m)$ for $m\ge1$ and
$$
           (x,y,z)=G(u^2,v^2,2uv),\qquad
           G=2^{2u(v-n)}v^{2v},\quad
           u=2^n,\quad v=u-1,\quad n\ge2 .
$$
\end{theorem}

\noindent\textbf{Scope.}
The non-elementary input is the comparison in the 14 December 2026
preprint \cite{H}. We specify its use in Section~\ref{spectral}.
The proof of that comparison is outside the scope of this note. The argument does not require
a general numerical $abc$ bound. It uses the cyclic coordinates
of Ju \cite{J}, with a single marked interval and orders at just one
embedding of the field of definition of the flags.

\smallskip
\noindent\textbf{Outline.}
Write $(x,y,z)=D(A,B,C)$ in primitive form with $A\ge B$ and
put $\Delta=A+B-C$. The decisive feature of the two sums
$$
               dh+\Delta=B,\qquad \delta(d-b)+\Delta=A
$$
is that the large divisors $d,\delta$ in the first summands
carry all the primes of $A,B$, respectively.
The small-size check in Sections~\ref{denom}--\ref{size} gives
$B>2^{384}$ for a putative exception. Above this threshold,
Section~\ref{apply} combines the two spectral inequalities with the
primitive valuations. It rules out $\Delta\ge51$ and restricts
the ratio $t=x/(z-x)$ to $(1,17)$. For each smaller odd $\Delta$,
Section~\ref{cover} proves a finite covering by bounds for denominators
of rational numbers attached to $t$. Section~\ref{last} tests those
bounds. Section~\ref{grid} gives a second proof for the last branches. All logarithms denoted by $\log$ are binary. We write $\ln$
for the natural logarithm, $v_p=\nu_p$ for the ordinary valuation,
$x_+=\max(x,0)$, and $\rad$ for the product of the distinct prime divisors.

\section{Primitive coordinates and Ko's family}\label{normalization}
We give the reduction in detail, including the equality case, to make
the assumptions of the computations explicit.
When $y=1$, strict increase of $m^m$ for positive integers
gives $z=x$. Hence assume $x\ge y>1$, write
$D=\gcd(x,y,z)$, $(x,y,z)=D(A,B,C)$ and $\Delta=A+B-C$. Call a solution with $4xy<z^2$
\emph{exceptional}.

Since $x^x<z^z<(x+y)^{x+y}$ we have $x<z<x+y$. Thus $C>A\ge B$ and $\Delta>0$.
Taking a $D$th root gives
$$
 D^\Delta=\frac{C^C}{A^A B^B}.
$$
In particular $\gcd(A,B)=1$, since any common prime would have
to divide $C$ as well. Convexity gives
$A\log A+B\log B\ge(A+B)\log((A+B)/2)>C\log(C/2)$,
since $A+B>C\ge2$. Consequently
$$
 \Delta\log D=C\log C-A\log A-B\log B<C.
$$
For each prime $p$, $C\nu_p(C)-A\nu_p(A)-B\nu_p(B)$ is nonnegative
and strictly below $C$. This last bound follows by multiplying it by
$\log p\ge1$ and comparing with the full sum. Thus the support of $C$ is precisely the
union of those of $A$ and $B$, and $C\mid AB$. Indeed, a prime of $A$ or $B$ must occur in $C$.
If $\nu_p(C)>\nu_p(AB)$, its coefficient is at least $C$. Write $C=d\delta$,
where $d$ is the part supported on primes of $A$. We have
$$
 A=ad,\qquad B=b\delta,\qquad \gcd(ad,b\delta)=1.
$$
In particular $a/\delta=x/z$ is in lowest terms. Put $h=\delta-a$,
$t=a/h$, $T=\log\delta$ and $\rho=\Delta/B$. Then
$$
 B-\Delta=dh,\qquad d/b=(1+t)(1-\rho),\qquad A/B=t(1-\rho).
$$
Hence $t>1$, $\delta/2<a<\delta$ and
$\gcd(\Delta,dh\delta)=1$.
In particular $a\ge2$, $\delta\ge3$ and the primes of $a,b$
divide $d,\delta$ respectively. Thus $a$ is also prime to $\Delta$.
It follows that $\Delta$ is odd, since $a,h,a+h$ cannot all be odd.
For primes $p\mid d$ and
$q\mid\delta$, write $(g,f)=(\nu_p(d),\nu_p(a))$ and
$(k,\ell)=(\nu_q(b),\nu_q(\delta))$. Then
$$
 \Delta\nu_p(D)=d(hg-af),\qquad
 \Delta\nu_q(D)=\delta((d-b)\ell-bk).
$$
Using nonnegativity, $d/b<1+t$ and $b\delta\equiv dh\pmod\Delta$,
we obtain
$$
 g\ge tf,\quad k<t\ell,\qquad
 \Delta\mid hg-af,\quad \Delta\mid a\ell-hk.
 \eqno\hbox{\normalfont(B1)}
$$
For the last congruence multiply $(d-b)\ell-bk$ by $h$
and cancel $b$, using $dh\equiv b(a+h)\pmod\Delta$.
Consequently $d\ge a^t$, $b<\delta^t$, and
$g\ell-fk$ is a positive multiple of $\Delta$. In fact
$h(g\ell-fk)=\ell(hg-af)+f(a\ell-hk)$, which is positive
also when $f=0$, and $\gcd(h,\Delta)=1$. Define
$$
 \begin{aligned}
 H(t)&=\log(1+t)+t\log(1+1/t),\\
 E_p&=\log d-t\log a,\qquad E_q=tT-\log b,\\
 U&=\log\operatorname{rad}(d),\qquad V=\log\operatorname{rad}(\delta).
 \end{aligned}
$$
Then $E_p+E_q=H(t)+\log(1-\rho)<H(t)$.
Summing the determinants with weights $\log p\log q$ gives
$$
 \Delta UV\le T E_p+(\log a)E_q< T H(t).
 \eqno\hbox{\normalfont(B2)}
$$
Since $B>hd\ge ha^t$ and $B<\delta^{1+t}$,
$$
 (1+t)T-H(t)<\log B<(1+t)T. \eqno\hbox{\normalfont(B3)}
$$

\subsection*{The gap and the equality case}
For every $q\mid\delta$, $a\ell-hk$ is a positive multiple
of $\Delta$. Thus
$$
 \Delta\le\Delta V\le h E_q<hH(t)<h(1+t)=\delta,
$$
since $H(1)=2$ and $H'(t)=\log(1+1/t)<1$ for $t>1$.

Put $K_0=d/a\in\mathbb Z$ and $\beta=b/\delta$. We have
$K_0\ge2$ since $d\ge a^t$. The reduced denominator $P_0$ of
$\beta$ satisfies
$$
 P_0^t\le\delta^t/b<(1+t)(1+1/t)^t<4^t.
$$
The first inequality uses $t\ell-k\ge t(\ell-k)$ for $k<\ell$,
the second follows from $B>ha^t$, and the last follows from
$H(t)<1+t$. Thus $P_0\le3$.

Write $L=a-h>0$. The gap identity gives
$$
 4\Delta=(4\beta-K_0)\delta^2+K_0 L^2.
$$
If $4\beta>K_0$ and $P_0\le2$, the coefficient $4\beta-K_0$ is a positive integer. This is impossible since
$4(\delta-1)\le\delta^2$. If $4\beta>K_0$ and $P_0=3$, then
$3\mid\delta$ and $\delta^2/3<4(\delta-1)$, giving
$\delta=3,6$ or $9$. For $3$ or $9$ all primes of $b$ divide
$3$ and $P_0=3$ forces $\beta=1/3$, impossible. For $6$,
$a=5$, $L=4$, hence $K_0L^2\ge32>4(\delta-1)$.
It follows that $4\beta\le K_0$, or $4xy\le z^2$.

If equality holds, $P_0=1$ or $2$. The latter would make
both $K_0$ and $\delta$ even. In the former case
$K_0=4\beta$ and $\gcd(d,b)=1$ imply $\beta=1$.
Thus $d=4a$, $b=\delta$, $\Delta=L^2$ and $\delta$ is odd.
No odd prime divides $a$, by (B1). Write $a=2^n$, $n\ge1$.
At $p=2$ we have $L^2\mid 2h-nL$, whence $L\mid2h$.
Since $L$ is odd and coprime to $h$, we obtain $L=1$.
This gives exactly Ko's family
$$
 \begin{aligned}
 a&=2^n,\quad \delta=2a-1,\qquad
 (A,B,C)=(4a^2,\delta^2,4a\delta),\\
 D&=2^{4a(2a-n-2)}\delta^{2\delta},\qquad n\ge1.
 \end{aligned}
$$
Indeed $\Delta=1$, and substitution into the formula for $D^\Delta$
gives the displayed positive integer and verifies the converse.
Replacing $n$ in this display by $n-1$ gives the parametrization
in Theorem~\ref{classification}. We henceforth assume strict inequality.

\section{Excluding small denominators}\label{denom}
The following two sections give a finite calculation independent of
the spectral comparison.
\begin{proposition}\label{basic}
Every exceptional solution satisfies $\delta>3\cdot10^6$ and
$B>2^{384}$. Moreover $\delta<\sqrt B$.
\end{proposition}
Both searches are implemented in \arith.
The first computation tests $3\le\delta\le 3\cdot10^6$.
Write $n=\lceil t\rceil-1$, $r=a-nh$, so $0<r\le h$.
For this computation only, write
$$
 P=\prod_{p^f\parallel a}p^{\lceil rf/h\rceil},\qquad
 Q=\prod_{q^\ell\parallel\delta}q^{1+\lfloor(h-r)\ell/h\rfloor}.
$$
By (B1),
$$
 P\mid d/a^n=:U_0,\quad Q\mid\delta^{n+1}/b=:V_0,
 \qquad W_0=U_0V_0=PQ w
$$
for a positive integer $w$. We have
$$
 X_0=\frac{\delta^{n+2}}{ha^n PQ} <3(1+t),\qquad
 w=X_0(1-\rho).
$$
Indeed $a^n P\ge a^t$, $\delta^{n+1}/Q\le\delta^t$ and
$(1+1/t)^t<3$. For $a\ge12$,
$$
 0<X_0-w<3(1+t)^2/a^t\le12/a\le1,
$$
since $2/(1+t)<\ln a$ makes $(1+t)^2a^{-t}$ decreasing.
Thus $w=\lfloor X_0\rfloor$.
For $a<12$ test every positive integer at most $X_0$.

Since
$$
 \operatorname{rad}(a)\operatorname{rad}(\delta)
 \le W_0<\delta^2(\delta/a)^n/h<3\delta^2/h,
$$
we need only enumerate coprime pairs $\delta/2<a<\delta$ with
$h<6J(a)J(\delta)$, where $J(i)=i/\operatorname{rad}(i)$.
Choose the member $i$ with larger $J$, choosing $a$ in a tie.
Group the other member $j$ by $2^k\le J(j)<2^{k+1}$. For each such
group, $|i-j|<12J(i)2^k$ suffices.

The program bounds $(\delta/a)^n$ by binary exponentiation, rounding
outward to multiples of $2^{-60}$ at each step and trying all possible
floors for $w$. The difference
$$
 \delta^{n+2}-W_0ha^n=V_0\Delta
$$
is positive and below $\delta W_0<3\delta^3<2^{128}$. Hence its least
nonnegative residue modulo $2^{128}$ must equal $V_0\Delta$.
Recover $V_0$ as the part of $W_0$ supported on primes of $\delta$,
and test integrality, (B1) at primes of $a,\delta$, the gap restrictions
and $4a(\delta/a)^n<W_0$. The last comparison uses a lower bound
on the left, with explicit equality detection if $n=1$.
The enumeration leaves no candidate. Thus $\delta>3\cdot10^6$ and
$T>21$.

\section{A finite search in the size of the smaller coordinate}\label{size}
Assume $B\le 2^{384}$. By (B3), $1<t<18$ since
$H(18)<6$ and $H'(t)=\log(1+1/t)\le1$.
The program uses two ranges
$2^{b_0}<B\le2^{b_1}$ with $(b_0,b_1)=(0,150),(150,384)$.
On each interval $[l,r]$ of length $1/2048$ it bounds $T$ by
$$
 \max\{21,b_0/(1+r)\}<T<(b_1+H(r))/(1+l),
$$
rounding outward to integral endpoints. Write $T_{\max}$ for the
rounded upper bound. For coprime positive $u,v$, put $s=u/v$,
$m=|vt-u|$ and
$$
 W=\left(\frac{d}{b}\right)^v
   \left(\frac{\delta}{a}\right)^u
 = F_{u,v}(t)(1-\rho)^v=\frac{N}{Q},\qquad
 F_{u,v}(t)=(1+t)^v(1+1/t)^u
$$
with $N,Q$ coprime. At the primes of $d,\delta$ respectively the
valuations of $W$ are $vg-uf$ and $u\ell-vk$.
Only one side can contribute to $Q$, and
$$
 \log Q\le mT. \eqno\hbox{\normalfont(B4)}
$$
Indeed if $vt\ge u$, only primes of $\delta$ can contribute and
their denominator exponents are at most $m\ell$. On the other
side they are at most $mf$ at primes of $a$.

Each interval uses one choice of $u/v$ with $v\le29$, selected by
estimated work. The search uses (B4) to enumerate $Q$. To bound
$N$ use the endpoints of $F_{u,v}$ and its minimum at $s$ if
present, with lower factor $1-v\rho$ by Bernoulli's inequality.
Throughout use (B2)--(B3) in the form
$$
 \Delta<\frac{H(t)T}{\max(1,\log\operatorname{rad}(NQ)-1)},
 \qquad \rho<\Delta\,2^{H(t)-(1+t)T}.
 \eqno\hbox{\normalfont(B5)}
$$
Here $UV\ge U+V-1$ and $\operatorname{rad}(NQ)\mid
\operatorname{rad}(d\delta)$. Before $N,Q$ are known use
$\Delta<H(t)T$. On any block $n\le T<n'$ one may bound
$T2^{-(1+t)T}$ by $(n+1)2^{-(1+l)n}$, by monotonicity.

At $(u,v)=(1,1)$ we have $W=C^2/(AB)>4$. The only other minimum
requiring a separate exclusion is $W=F_{2,1}(2)=27/4$.
By (B5), $\rho<6T2^{6-2T}<2^{-28}$. If $W=27/4$, then
$$
 F_{2,1}(t)-27/4=\frac{(t-2)^2(4t+1)}{4t^2}
              =\frac{27\rho}{4(1-\rho)} .
$$
This implies $0<|t-2|<.01$, hence $|t-2|\ge1/h>1/\delta$.
But now $H(t)<4$ and $\rho\delta^2<4T2^{4-.99T}<.001$,
whereas the identity with $|t-2|\ge1/\delta$ implies
$\rho\delta^2>0.07$ since $(4t+1)/(4t^2)>1/2$ in this interval.
Any other occurrence at or
below the minimum reaching the continued fraction stage stops the computation.

\subsection*{An integer test}
For speed the second range uses two further exact tests.
Here $T<195$, so that $\rho<6\cdot 195\cdot 2^{-150}<2^{-128}$.
Write $X=a/\delta$, $Y=b/d$.
In this notation
$$
 W=X^{-u}Y^{-v}=N/Q
$$
as above.
Apply these tests only if $s=u/v\notin[l,r]$.
Put $\sigma=\operatorname{sgn}(vt-u)$ and
$m=|vt-u|$, and let $m_0,m_1$ be the minimum and maximum of $m$
on the interval. For every prime $p$, set
$n=\nu_p(W)$, $e=\nu_p(X^\sigma)$.
Then
$$
  e\le n/m,\qquad ue\equiv-\sigma n\pmod v .
$$
Indeed $n-me=v(g-tf)\ge0$ for primes of $d$,
$n-me=v(t\ell-k)>0$ for primes of $\delta$, and both sides
vanish elsewhere. The congruence follows directly from $W$.

For $p^j\parallel Q$, $-e$ is at least the least integer $z$
with $z\ge j/m_1$ and $uz\equiv -\sigma j\pmod v$.
The product of these $p^z$ therefore divides $\delta$ or $a$,
according to the sign. Reject $Q$ if even a lower bound on
the binary logarithm of the product reaches the upper bound on $T$.
For this purpose $\log_2 p$ may be bounded below by truncating
$p$ to its twelve leading bits before applying the logarithm routine.

Choose integers $E,L$ congruent to $-\sigma u^{-1}$ modulo $v$,
with $E\ge1/m_0$ and $L\le1/m_1$. For $v=1$ impose no congruence.
Put
$$
 K=N^E Q^{-L},\qquad
 J_0=Q^{(\sigma+uL)/v}N^{-(\sigma+uE)/v}.
$$
The two valuation conditions just proved show that every valuation
of $K/X^\sigma$ is nonnegative and divisible by $v$.
Thus for an integer $j\ge1$ we have
$$
 X^\sigma=K j^{-v},\qquad Y^\sigma=J_0j^u .
$$
Consider the positive function
$$
 F(q)=(K q^{-v})^\sigma+(J_0q^u)^\sigma,\quad q>0.
$$
It is strictly convex, and
$$
 1<F(j)=1+\Delta/C<1+2^{-128},\quad
 j F'(j)=\sigma Y(u-vt(1-\rho))<0 .
$$
The last sign holds because $m\ge1/4096$, $t<18$ and $v\le29$.
Consequently, if any nonnegative integer $j_0$ satisfies
$$
 F(j_0)>1+2^{-128},\qquad F(j_0+1)<1,
$$
where $F(0)=+\infty$, there is no permitted $j$.
In fact $j\le j_0$ would put $F(j)$ above the permitted interval
by convexity, and $j\ge j_0+1$ would force $F'(j)>0$ or
$F(j)<1$. The program selects trial integers by floating-point estimates
and Newton iteration but verifies both inequalities by exact integer
arithmetic. Failure to certify a rejection returns to the usual
continued fraction enumeration.

\subsection*{Recovering the primitive ratio by continued fractions}
We have $F_{v,u}(1/t)=F_{u,v}(t)$. Work separately on each side
of the minimum, inverting $t$ and exchanging $u,v$ on the left.
Write $Z$ for the transformed argument, $i,j$ for the transformed
exponents, and $r_*$ for the upper endpoint of its interval.
Then $jZ>i$, and $F_{i,j}(Z)>N/Q$.
Using $L_0=2^{2T_{\max}+25}$, enclose the root
$F_{i,j}(\xi)=N/Q$ above $i/j$ between $x_0/L_0$ and
$(x_0+4)/L_0$. The program checks both inequalities using integers
after Newton iteration or the quadratic formula. It checks
$j x_0>iL_0$ as well. Integration of
$(\ln F_{i,j})'(z)=(jz-i)/(z(z+1))$ and
$-\ln(1-\rho)\le2\rho$ gives
$$
 0\le Z-x_0/L_0\le 4/L_0+
 \frac{2v\rho\,r_*(1+r_*)}{jx_0/L_0-i}. \eqno\hbox{\normalfont(B6)}
$$
The original exponent $v$ is used in this inequality.

Two optional shortcuts reduce the number of continued fractions.
For $s=1$, we also have $\rho\le 3\Delta/(Q\delta^2)$.
Recall that $P_0\le3$.
Since $d/a$ is integral, $W=(d/a)/(b/\delta)$ shows that the
numerator of $b/\delta$ is divisible by $Q$.
When $l>1$, (B1) gives
$$
 a\mid K_1=\prod_{p\mid N}p^{\lfloor\nu_p(N)/(l-1)\rfloor}.
$$
In this case $Z=t$. If (B6) gives a short interval for
the integer $K_1/Z$, try each integer and reduce the fraction
to recover $a,h$.

For other slopes with $r\le5/2$, let $W_{11}$ be the analogous
fraction at $(1,1)$. Its denominator is at most $2^{(t-1)T}$.
The distance of $W_{11}$ from $F_{1,1}(x_0/L_0)$ is at most
$25|Z-x_0/L_0|+8\rho$. Indeed $F_{1,1}$ is invariant under
inversion, $F_{1,1}(t)<8$ and the derivative has modulus
below $25$ along the segment since the code checks $x_0/L_0>1/5$.
On selected blocks the program brackets $F_{1,1}(x_0/L_0)$ by
fractions of determinant $\pm1$ with denominators summing to more
than the denominator bound. Every reduced fraction strictly
between them has denominator at least that sum. Reject the block
if both bracket endpoints are farther away than the error bound.

For each remaining integer $n\le T<n+1$, write $Z=P'/Y'$ in
lowest terms, so $Y'=h$ on the right and $Y'=a$ on the left.
Bound $Y'$ using $2^n\le\delta<2^{n+1}$ and the interval for $t$.
Choose a continued fraction convergent $a_0/b_0'$ of $x_0/L_0$
with denominator at most this upper bound on $Y'$. Equation (B6)
bounds the integer
$$
 k'=P'b_0'-Y'a_0=Y'(b_0'Z-a_0).
$$
For $k'=0$ only the convergent itself is possible. For each nonzero
$k'$ the preceding convergent supplies the inverse of $a_0$ modulo
$b_0'$ up to sign. Enumerate that residue class of $Y'$ in its
bounds, test primitivity and recover $a,h,\delta$. These steps
also apply when $b_0'=1$, in which case every integer belongs to
the residue class.

If $s<t$ every prime of $a$ divides $N$, and if $s>t$ every prime
of $\delta$ divides $N$, by (B1). After that check use
$$
 (d/b)^v=Na^u/(Q\delta^u)
$$
to recover $d,b$ by cancellation and exact roots. Test
$0<b\delta-dh<\delta$, $b\delta-dh\le6T_{\max}$ and
$4ab<d\delta$. Every exceptional solution would pass.

\subsection*{Results of the size check}
Use GNU C++17 on a 64-bit Linux system with GMP and its C++ wrapper.
Run the commands at the top of \arith, keeping
assertions enabled. All exclusions use integers. The preliminary
enumeration uses unsigned arithmetic modulo $2^{128}$ for the
difference and exact or outward-rounded bounds elsewhere.
In the second enumeration, the integer parts of powers of two with fractional exponents are bounded above using integer roots. Binary logarithms use
fourteen successive squarings after range reduction, rounding
down to 128 fractional bits. The resulting lower bound has error
less than $2/16384$. Each rounding costs at most $2^{-127}$
in the logarithm, and discarded final digits cost less than
$2^{-14}$. Floating point selects slopes and trial integers,
so counts may vary with the implementation.

The following counts include repeated tests on interval boundaries.
$$
\begin{array}{lrr}
 &B\le2^{150}& 2^{150}<B\le2^{384}\\ \hline
 \text{Cells}&10\,944&33\,902\\
 \text{Denominators tried}&245\,799&8\,548\,951\\
 \text{Denominators retained}&245\,799&4\,771\,955\\
 \text{Reduced fractions}&11\,179&18\,111\,270\\
 \text{Discarded by the integer test}&0&17\,298\,496\\
 \text{Continued fraction tests}&11\,179&812\,774\\
 \text{Candidates for final tests}&804&0\\
 \text{Unresolved}&0&0
\end{array}
$$

Thus $B>2^{384}$. To see the last assertion, note that
$b/\delta>1$ when $1<t\le5/4$. Indeed
$4<W_{11}<4+(t-1)^2/t$, and since the denominator of $b/\delta$
is at most $3$, the positive number $d/a-4b/\delta$ is at least
$1/3$. This gives $b/\delta>t/(3(t-1)^2)\ge20/3$.
For $t>5/4$ use $b/\delta>\delta^{t-1}/(3(1+t))>1$
by $\delta>3\cdot10^6$. Thus $\delta<\sqrt B$, proving Proposition~\ref{basic}.\hfill$\square$

\section{A spectral inequality for a chosen divisor}\label{spectral}
We use the independent orders comparison of \cite[Theorem 10.2,
Lemma 10.3]{H} with the cyclic coordinates of \cite[Sections 2--5]{J}.
The argument uses one order on a single interval and no auxiliary marks.
We give the local computation to specify all constants, including
the cost at primes with weight zero.

\begin{theorem}\label{divisor}
Assume the spectral comparison of \cite[Theorem 10.2, Lemma 10.3]{H}.
Let $B>2^{384}$ and $0<\Delta<\sqrt B$ be coprime integers and let
$d$ be any positive divisor of $B-\Delta$. Define
$$
 \begin{aligned}
 M(1)&=M(2)=0.670,& M(3)&=0.475,\\
 M(4)&=0.310,& M(g)&=1.175/g\quad(g\ge5).
 \end{aligned}
$$
Then
$$
 \begin{aligned}
 0.334\log_2 d-0.1\log_2 B
 &\le 7.9+\sum_{p\mid d}M(v_p(d))\log_2 p \\
 &\quad+\sum_{p\mid B\Delta}
       (2-v_p(B\Delta)/30)_+\log_2 p.
 \end{aligned}
$$
\end{theorem}
\begin{proof}
In the proof let $H_0=\ln B$, $\rho=\Delta/B$, and put
$$
 l=7/2,\quad r=53/2,\quad I=[l,r),\quad
 d\mu=dz/z^2,\quad J=\mu(I)=1/l-1/r.
$$
Write $g_p=v_p(d)$, and call a prime measured if $g_p\ge3$.
Let $L=\sum_{g_p\ge3}g_p\ln p$.
If $L\le H_0/5$ the conclusion follows immediately since
$M(g)\ge0.334g$ for $g=1,2$. Assume henceforth $L>H_0/5$.

\subsection*{The data and stability}
Take $W^{30}=\rho$, $\zeta$ a primitive thirtieth root of unity,
$F=\mathbb Q(\zeta+\zeta^{-1})$, and $E/\mathbb Q$ finite
Galois containing $W$ and $\zeta$. Thus $E$ is totally imaginary
and $[F:\mathbb Q]=4$. Put
$$
 P=\begin{pmatrix}1&\zeta\\1&\zeta^{-1}\end{pmatrix},
 \qquad R(w)=(w,1)P.
$$
The determinant is a unit since $\zeta^2$ has order $15$.
At $p=3,5$ inertia in $\mathbb Q(\zeta)$ fixes the prime-to-$p$
roots of unity and does not contain complex conjugation.
All other primes are unramified. Thus $\mathbb Q(\zeta)/F$ is
unramified at finite places. In $F$ the local ramification indices
at $3,5$ are $2,4$ respectively, with normalized different
valuations $1/2,3/4$.
At each embedding $\iota$ use the determinant-one metric
$$
 \|x\|_\iota=|\det(\iota P)|^{1/2}
              \|x(\iota P)^{-1}\|_2.
$$
The metric is compatible with conjugation, and the mean logarithm
of the determinant factor vanishes.

Use order three on $I$ at the identity embedding of $F$, and
zero everywhere else. For each automorphism $\sigma$ of $E$
fixing $F$ the mark is $\sigma^{-1}[R(W)]$, hence the evaluated
line is $[R(W)]$ as required by \cite[(10.6)]{H}.
Take the order itself for the envelope in \cite[(10.3)]{H} since
every complex conjugation fixes $F$. Use separate classes for
the distinct automorphisms, giving positive reflected interactions.
The height of every mark is
$$
 h=H_0/30+\tfrac12\ln(1+\rho^{1/15}),
$$
since $\sigma^{-1}$ can only interchange the rows of $P$, while
the finite pole mass of $W$ is $H_0/30$.

At $v\mid p$ normalize $v(p)=1$, multiplying by $\ln p$ in
global sums. For measured $p$ put $t=g_p-v_p(30)$, and at each
$v\mid p$ choose a thirtieth root of unity $\omega$ so that
$$
 y=W/\omega-1\in\mathbb Q_p,\qquad
 v(y)=v_p(B-\Delta)-v_p(30)\ge t.
$$
Indeed $W^{30}=1-(B-\Delta)/B$ and the principal thirtieth
root is given by the $p$-adic logarithm and exponential, since
$t\ge2$. Use the flag $[R(\omega)]$ with weight $2t/30$ in
units of $\ln p$. Complex conjugation takes $R(\omega)$ to
$\omega^{-1}R(\omega)$, so this flag is defined over $F$
and has height $\tfrac12\ln2$. Elsewhere use $[1:0]$ with weight zero.

The total flag mass is at least $2(L-\ln30)/30$.
For any one positive-weight flag the product formula on $W-\omega\ne0$ bounds
its mass by $2(H_0/30+\ln2)/30$, using the finite poles of $W$
and the upper bound $2$ for $|W-\omega|$ at infinity.
The map $w\mapsto[R(w)]$ is injective. No mark equals a
positive-weight flag, since the parameter of any conjugate mark
is a conjugate of $W$ or its inverse and cannot be a root of unity.
The total mark mass is $3J/4$. Since $H_0>384\ln2$ and
$L>H_0/5$, the total flag mass exceeds both twice the single-flag
bound and the entire mark mass. This proves stability for
\cite[(10.1)]{H}.

\subsection*{The exact comparison used here}
Put $e=[E:\mathbb Q]$ and $n_v=[E_v:\mathbb Q_p]/e$ for $v\mid p$.
Write $\alpha_v,w_v$ for the flag and its weight, now with the factor
$\ln p$ included in $w_v$. Let $\mathcal V_v$ denote the sum of pivot
valuations over the relative frame of $F$, integrated over base
frequency $u\in[1,p)$ with measure $du/u^2$. A slot of frequency
$z=p^s u\in I$ has three layers. Its two column shifts have valuations
$\pm z w_v/2$ in natural log units, and its pivots are multiplied
by $p^{-s}$. Let $\mathcal C_v$ be the integral of the pair contacts
for distinct slots, counted once and multiplied by $3\cdot3$.
Both $\mathcal V_v$ and $\mathcal C_v$ use $\ln p$ as valuation of $p$
before weighting.

Let $\mathcal A_*$ be the archimedean form in \cite[(10.4)--(10.5)]{H},
and let $\delta_p$ be the normalized different valuation in $F$,
so $\delta_3=1/2$, $\delta_5=3/4$ and the other values vanish.
With these conventions the consequence of \compref\ we need is
$$
 \sum_v n_v\big(\mathcal V_v-4w_v h(\alpha_v)\big)
 \le 3Jh+\frac{2}{e}\mathcal A_*+
    \frac12\sum_v n_v\mathcal C_v
    +\frac{9J}{4}\sum_p\delta_p\ln p .
 \num{H}
$$
Indeed the relative gain has the factor $[F:\mathbb Q]^{-1}=1/4$,
and just one embedding contributes to its squared-order term.
Multiplying the comparison by $4$ yields (H). In particular the
flag cost is paid once per place, independently of $J$. The
identity $p^{-s}du/u^2=dz/z^2$ turns isolated pivot bounds into
integrals on $I$.

\subsection*{Three layers at a single slot}
We give details of the calculation underlying \cite[(5.1)--(5.2)]{J}
for this choice of data. Use the local component $S$ of the frame
in \cite[(10.7)]{H}, with evaluation $\theta$ and kernel generator
$\eta$. More precisely $S$ is the component of
$W(\mathcal O_{\mathbb C_p}^{\flat})\otimes_{\mathbb Z}\mathcal O_F$
selected by the identity embedding and the slot's Frobenius shift,
where $W(\cdot)$ here denotes the ring of Witt vectors. Denote a multiplicative bracket of valuation $a$ by $T_a$,
in the valuation units at this slot. Thus products add the bracket
indices, and for $a\ge0$ the bracket belongs to $S$.
These brackets refer to the Frobenius translate for the slot in
question. For a scalar $c$ write $[c]$ for a multiplicative lift
evaluating to $c$, distinguished from the algebraic lift
$\widetilde c$. Only compatible choices for finitely many scalars
will be needed. The basic facts used below are
$\theta(S)=\mathcal O_{\mathbb C_p}$, $\ker\theta=\eta S$ and
$[c]S=T_{v(c)}S$.

Suppose, modulo $\eta^3$, that the row is
$$
 (1,[c](1+\eta P_1+\eta^2P_2)),\qquad v(c)=d_0\ge0,
$$
where
$$
 P_1\in T_{-a}S,\quad v(\theta P_1)\ge-b,\quad
 v(\theta P_2)\ge-D,\quad D\ge\max(a,2b),
$$
with $a,b\ge0$. Negative bracket powers are interpreted in the
localization by nonzero brackets, which maps to the thickening
after inverting $p$. The three isolated pivots sum to at least $-(D-d_0)_+$.
Indeed, the first pivot is zero. For integral inputs $X,Z$ with
first layer zero, write $X+[c]Z=\eta Y$ with $Y\in S$.
The second pivot is $-u=\min(0,d_0+v(\theta P_1))$ by the
reading $\theta(Y+[c]P_1Z)$, using the inputs $(-[c],1)$ and
$(\eta,0)$. Its vanishing forces $v(\theta Z)\ge u$.
Write $Z=[z]+\eta Z_1$ with $v(z)\ge u$ and $Z_1\in S$,
allowing $[z]=0$. The third reading evaluates
$$
 (Y+[c]P_1[z])/\eta+[c]P_1 Z_1+[c]P_2 Z.
$$
The first term has valuation at least $\min(0,d_0-a+u)$.
To see this, factor out a bracket of that valuation from the
numerator. What remains is integral with zero evaluation,
hence divisible by $\eta$ in $S$. The last two terms have
valuations at least $-u$ and $d_0-D+u$. Since
$2u\le(D-d_0)_+$, this proves the claim. Imposing any earlier
slots only restricts the inputs to each layer, preserving these
lower bounds.

We next supply the coefficient bounds used in the claim.
For an integral coordinate $q$ with
$q^{30}=p^m h_1$, $h_1\in\mathbb Z_p^\times$, $m\ge0$,
choose multiplicative lifts $[q],[p]$ first and set
$[h_1]=[q]^{30}/[p]^m$, a unit lifting $h_1$. In the relative frame
$$
 p/[p]=1+\eta V/[p],\qquad h_1/[h_1]=1+\eta Z,
$$
with $V,Z\in S$ and $v(\theta V),v(\theta Z)\ge\delta_p$.
Indeed the differences $p-[p]$ and $h_1-[h_1]$ in the absolute
frame are divisible by its kernel parameter. By
\cite[(9.5), (10.9)]{H} this parameter becomes $\eta$ times
an integral element with evaluation of valuation $\delta_p$.
For the unit term, division by $[h_1]$ leaves this bound unchanged.
The unique lift $\widetilde q/[q]$ in the thickening has the
expansion
$$
 (1+\eta V/[p])^{m/30}(1+\eta Z)^{1/30}
 \pmod{\eta^3}.
$$
For $m>0$ and $p\nmid30$ one can therefore take
$(a,b,D)=(1,1,2)$. For $m=0$ and $p\nmid30$ this lift has
integral coefficients and there is no loss.

For $p\mid30$ expand the linear coefficient using
$$
 1/30=(30/p)^{-1}[p]^{-1}(1+\eta V/[p])^{-1}.
$$
More explicitly put $U_1=V/[p]$, $C_1=(30/p)^{-1}/[p]$. One can take
$$
 \begin{aligned}
 P_1 &= C_1(m U_1+Z),\\
 P_2 &\equiv C_1^2\left(\tfrac12m(m-30)U_1^2+
          m U_1 Z-\tfrac{29}{2}Z^2\right)-U_1P_1\pmod\eta .
 \end{aligned}
$$
When $m>0$ take
$$
 a=2,\qquad b=2-\delta_p,\qquad D=4-2\delta_p+v_p(2).
$$
When $m=0$ take
$$
 a=1,\qquad b=1-\delta_p,\qquad
 D=\max(1,2-2\delta_p+v_p(2)).
$$
In fact the bracket denominators in the linear coefficient have
exponent at most $a$. The binomial quadratic terms have
evaluated valuation at least $-2b-v_p(2)$, and the expansion
of the linear coefficient's denominator contributes a term
of valuation at least $-b-1+\delta_p$. This proves the stated
bounds without treating a bracket as a rational constant.
For $q\in\mathbb Q_p^\times$ of either sign of valuation,
the same calculation with powers $m,1$ in place of $m/30,1/30$
gives $(a,b,D)=(1,1,2)$ for $\widetilde q/[q]$ at every prime.

\subsection*{Application to the chosen valuations}
At weight zero we can work with $(1,q)$, using the integral
coordinate $q=W$ or $1/W$. At positive weight we can use the
row $(1,y)$ in flag coordinates before the two opposite shifts.
We justify both changes of coordinates. The splitting extension
$F(\zeta)/F$ is unramified at finite places, so integral
constants in it lift integrally to the slot component. This follows
also by writing the extension over the completion of $F$ using
unramified constants, which lift in the Witt vector factor.
The matrix $P$ is unimodular. In the positive case write
$$
 R(W)=R(\omega)+y(\omega,0)P.
$$
The two rows $R(\omega),(\omega,0)P$ form an integral basis,
since their determinant is $-\omega\det P$.
Its change from the original flag basis is lower triangular
and unimodular. Moving this change to the input side of the shifts
multiplies the lower left entry by a bracket of nonnegative
valuation. It thus remains integral and invertible. These changes
are made separately for the isolated bounds.

At zero weight put $m=v_p(B\Delta)$. For $p\nmid30$ the loss
in the three-layer sum is zero if $m=0$ and at most
$(2-m/30)_+$ otherwise. For $p=2,3,5$ and $m>0$ the corresponding
bound is $(D-m/30)_+$ with $D=5,3,5/2$ respectively. For
$m=0$ at these three primes it is $3,1,1$ respectively. Thus
it suffices at zero weight to add
$$
 e_2=3,\qquad e_3=e_5=1,\qquad e_p=0\quad(p\nmid30)
$$
to the ordinary loss just given.

At a positive-weight slot of frequency $z$ put $x=2zt/30$,
$s=v(y)\ge t$ and $b_*=\min(x/2,s-x/2)$.
Factor out the entry of smaller valuation from the shifted row,
interchanging columns if necessary. This adds $b_*$ to each
pivot, since the factored scalar has evaluation of that
valuation. The remaining ratio is a bracket times the algebraic
lift of $y$ or $1/y$, of total valuation $|s-x|$.
The calculation above with $(a,b,D)=(1,1,2)$ gives a lower
bound for the three-layer sum of
$$
 3b_*-(2-|s-x|)_+.
$$
For fixed $x$ this expression is nondecreasing in $s$, on
both sides of $s=x$. We may therefore replace $s$ by $t$.
The bounds on shifts extend from the value group to real
frequencies by continuity, as in \cite[(10.7)]{H}.

We now use (H). After subtracting the flag charge $4(2t/30)\tfrac12\ln2$,
the lower bound at a measured place divided by $J$ is
$\Theta t-\mathcal L(t)$ in units of $\ln p$, where
$$
 \Theta=\frac{3(\ln(225/(lr))+2-30/r)-4\ln2}{30J},
 \qquad 0.334<\Theta<0.335,
$$
$$
 \mathcal L(t)=J^{-1}\int_I (2-t|1-z/15|)_+\,d\mu.
$$
Here the formula for $\Theta$ follows by integrating
$3\min(z/30,1-z/30)$. For $t\ge3$ the support of the integrand
is contained in $I$, and
$$
 \mathcal L(t)=-\frac{t}{15J}\ln(1-4/t^2).
$$
Thus $t\mathcal L(t)$ decreases by the logarithm series.
Direct substitution gives
$$
 \mathcal L(3)<0.475,\quad\mathcal L(4)<0.310,\quad
 5\mathcal L(5)<1.175.
$$
For $t=2$ one obtains $\mathcal L(2)<0.944$ by integrating on
$[l,15]$ and $[15,r]$.

At measured primes outside $30$ we have $t=g_p$, giving
$\Theta t-\mathcal L(t)\ge0.334g_p-M(g_p)$.
At measured primes dividing $30$ we have $t=g_p-1$.
If $g_p=3$ the extra loss is at most
$0.335+0.944-0.475<1$, and for $g_p\ge4$ it is at most
$0.335+0.475<1$. This is covered by $e_p$ in each case.
At unmeasured primes dividing $d$, use $0.334g_p\le M(g_p)$.
No prime is charged $e_p$ twice.

\subsection*{Global costs}
For completeness we compute the remaining terms after division
by $J\ln 2$, using \cite[(5.2), Section 8.1, (10.4)--(10.5)]{H} and \cite[(2.1), (3.2)]{J}.
The mark height term is
$$
 \frac{3h}{\ln2}=0.1\log_2 B+
             \tfrac32\log_2(1+\rho^{1/15})
 <0.1\log_2 B+0.001
$$
since $\rho<2^{-192}$. Put $a=1/r$, $b=1/l$, $f(x)=x\ln x$
and $\Gamma=\gamma+\ln(2\pi)>2.41508$ as in
\cite[Section 3.3]{J}. For each active automorphism the diagonal part of the archimedean
form has coefficient $9/2$ on $f(b)-f(a)-f(J)-\Gamma J$.
There is one conjugate partner at each embedding. Its integral is
$f(2b)-2f(a+b)+f(2a)$ and each pair is counted once. The interaction
has a plus sign because the classes differ. Accounting for the active
fraction $1/4$, the factor $1/2$ in (10.5) of \cite{H}, and the
multiplication by $4$, the direct and reflected archimedean
costs together are
$$
 \frac{9}{4J\ln2}
 \left(f(b)-f(a)-f(J)-\Gamma J+
       \tfrac12 f(2b)-f(a+b)+\tfrac12 f(2a)\right)
$$
which is below $-4.9701$. The different cost is
$$
 \tfrac94(\tfrac12\log_2 3+\tfrac34\log_2 5)<5.7014.
$$
For the contact term only positive prime powers $q=p^j<r/l$
with $q\equiv\pm1\pmod{30/p^{v_p(30)}}$ can occur.
Indeed the two shifts use the same component exactly when the
residue embedding agrees, by \cite[(6.3), (6.17), (10.7)]{H} and
\cite[Section 3.2]{J}. The candidates are $2,3,4,5,7$ and
only $5$ qualifies. Its contact in the high slot is $1/4$,
giving total normalized cost
$$
 \frac{9\log_2 5}{8J}\left(\frac1{5l}-\frac1r\right)<0.2045 .
$$
All stated decimal bounds can be checked by reducing logarithm
arguments to $[1,2]$ and using the first twenty odd terms of
$2\operatorname{arctanh}((x-1)/(x+1))$, with tail below $10^{-19}$.
For $\Gamma$ use $\gamma\ge\sum_{j=1}^{256}j^{-1}-\ln256-1/512$
by the trapezoid inequality for $1/x$, and Machin's formula for $\pi$
with the alternating series bounds. The bound on the small height remainder follows already from
$\ln(1+x)\le x$ and $\rho^{1/15}<2^{-12}$.
Combining the normalized costs and the losses $e_p$ gives
$$
 0.001-4.9701+5.7014+0.2045+3+\log_2 15<7.9 .
$$
The local lower bounds now give the claimed inequality.
\end{proof}

\section{Two applications of the divisor estimate}\label{apply}
Return to the notation of Section~\ref{normalization}. Suppose
there is an exceptional solution. By Sections~\ref{denom}--\ref{size},
$T>21$, $A\ge B>2^{384}$ and $\Delta<\delta<\sqrt B$.
The two pairs of arguments $(B,d)$ and $(A,\delta)$ satisfy the
hypotheses of Theorem~\ref{divisor}, since $B-\Delta=dh$,
$A-\Delta=\delta(d-b)$ and $\gcd(AB,\Delta)=1$.
Define
$$
 \begin{aligned}
 O(m)&=(2-m/30)_+,\qquad F_0=7.9+(59/30)\log\Delta,\\
 L_1&=\sum_{p\mid d}M(g)\log p
             +\sum_{q\mid\delta} O(k+\ell)\log q,\\
 L_2&=\sum_{p\mid d}O(f+g)\log p
             +\sum_{q\mid\delta} M(\ell)\log q .
 \end{aligned}
$$
Then
$$
 \begin{aligned}
 (.234t-.1)T &\le F_0+.34+L_1,\\
 (.234-.1t)T &\le F_0+.1\log t+L_2 .
 \end{aligned} \num{S}
$$
For the first inequality use $\log d\ge t(T-\log(1+1/t))$ and
$\log B=\log d+T-\log(1+t)-\log(1-\rho)$.
The correction is at most
$.234/\ln2-.1\log(1-\rho)<.34$ since $\rho<2^{-192}$.
For the second, $\log A\le(1+t)T+\log t$ follows from
$A/B=t(1-\rho)$. The cost of primes in $\Delta$ is at most
$(59/30)\log\Delta$ in each instance.

\subsection*{Two coarse bounds}
Let $j=\lceil t\rceil-1$. Each prime of $d$ divides $d/a^j$
and each prime of $\delta$ divides $\delta^{j+1}/b$. Indeed
$g-jf>0$ and $(j+1)\ell-k>0$ by (B1). Thus
$$
 U+V\le E_p+E_q+(t-j)\log a+(j+1-t)T<T+H(t).
$$
Using $L_1\le2(U+V)$ and (B2), we obtain
$$
 (.234t-.1)T<8.24+2\log(H(t)T)+2(T+H(t)).
$$
This forces $t<17$. At $t=17,T=21$ the left side exceeds
the right side by more than $3$. The difference increases in either
variable for $t\ge17,T\ge21$, using $H'(t)=\log(1+1/t)<.09$.
Also $U+V\le1+UV$, since $U,V\ge1$. Thus (S) and (B2) give
$$
          (.234t-.1-2H(t)/\Delta)T<10.25+2\log\Delta .
          \num{C}
$$

\subsection{Large values of the gap}
Suppose $\Delta\ge51$. We use the necessary inequality
$$
 (.234t-.1-2H(t)/\Delta)T\le10.25+2\log_2\Delta .
$$
Since $H(t)/(.234t-.1)$ decreases for $t\ge1$ by
$tH'(t)<H(t)$, we get
$$
 \log_2 3\le UV <H(t)T/\Delta
 \le \frac{2(10.25+2\log_2\Delta)}{.134\Delta-4}<16 .
$$
The fraction decreases for $\Delta\ge51$ and is below $\log_2 3$
at $301$, so $\Delta<301$. The function
$$
 t\longmapsto \frac{.234t-.1-2H(t)/51}{1+t}
$$
increases by $(1+t)H'(t)-H(t)=-\log_2 t$.
Its value at $2$, multiplied by $384$, exceeds $33$.
Since $(1+t)T>\log_2 B>384$ and
$10.25+2\log_2 301<28$, we obtain $t<2$ and
$$
 (1+t)T\le\frac{2(10.25+2\log_2 301)}{.134-4/51}<970.
$$
It follows that $2^{384}<B\le A<2^{1000}$, $\delta>2^{128}$
and $d\ge a>\delta/2>2^{127}$.

As $UV<16$, at least one of $M=A,B$ has radical $r<16$.
The opposite radical is below $2^{16/\log_2 r}$, hence below
$65536$ for $r=2$, $2048$ for $r=3$, and $128$ for $r\ge5$.
Denote the corresponding upper bound by $P$. If $M=A$,
then $M-\Delta=\delta(d-b)$, while if $M=B$ then
$M-\Delta=dh$. Thus the product of all prime powers supported
on primes $\le P$ in $M-\Delta$ exceeds $2^{127}$.
Furthermore the indicated divisor $\delta$ or $d$ has at most
six distinct prime factors, since the first seven primes have
product $510510>65536$. At least one prime $q\le P$ with
$q\nmid M$ therefore has $q^{\nu_q(M-\Delta)}>2^{21}$.

The program \largecheck enumerates each such $M$ as
a prime power or a product of powers of two distinct primes.
For each eligible $q$ it takes the least power $m$ of $q$ at
least $2^{21}$. At least one residue $M\bmod m$ must equal
$\Delta$. For each odd residue in $[51,301)$, trial division
of $M-\Delta$ determines its full part supported on primes at most
$P$. The run includes the redundant endpoint $M=2^{384}$. Among $720\,350$ integers and $25\,010\,624$ residue tests,
only $250$ residues passed the interval and parity restrictions.
None passed the prime power test, completing this exclusion.

\section{A finite covering for small odd gaps}\label{cover}
It remains to treat $\Delta=1,3,\ldots,49$. In particular
$$
        \rho <49\cdot 2^{-384}<2^{-370}.
$$
For each $j=1,\ldots,16$ take the interval $[j,j+1]$.
It may be discarded if
$$
 \left(.234j-.1-\frac{2H(j+1)}{\Delta}\right)
     \max\{21,384/(j+2)\}>10.25+2\log\Delta .
$$
Indeed a positive coefficient is necessary for this test to succeed,
and the conclusion then follows from (C) and (B3).

Our aim on every other interval is to certify a bound for at least
one rational denominator. This works even when (S) permits unbounded
$T$. For \emph{any} positive integers $u,v$, including noncoprime
pairs, set
$$
 W_{u,v}=(d/b)^v(\delta/a)^u
        =F_{u,v}(t)(1-\rho)^v .
$$
Inequalities (B1) and (B4) still apply. If $w\equiv a/h\bmod\Delta$
and $u\equiv vw\bmod\Delta$, both $vg-uf$ and $u\ell-vk$
are divisible by $\Delta$. Therefore $W_{u,v}$ is the
$\Delta$th power of a rational number. For $\Delta=1$ take $w=0$.

\subsection*{A covering by rational directions}
Use a subinterval $L<t<R$ of a unit interval in $[1,17]$, and
fix $w\equiv a/h\pmod\Delta$. Since $a,h,\delta$ are coprime
to $\Delta$, we have $(w(w+1),\Delta)=1$. Take a cutoff
$32\le K\le72$. We require that
$(1+R)\max(\operatorname{den}(L),\operatorname{den}(R))\le3\cdot10^6$.
In particular a permitted $t$, which has denominator
$h>3\cdot10^6/(1+R)$, cannot coincide with an endpoint.

For each $0\le f\le K$ let $g_0$ be the least integer $>Lf$
congruent to $wf$ modulo $\Delta$. For each $1\le e\le K$ let
$k_0$ be the greatest integer $<Re$ congruent to $we$ modulo $\Delta$.
Check $g_0\ge Rf$ and $k_0\le Le$ for each index, so $g\ge g_0$
and $k\le k_0$ for the corresponding primes, where $e=\ell$.
Ignore the first type if $g_0-Rf>H(R)$, and the second if
$k_0<0$ or $Le-k_0>H(R)$. These cases would require more than
the entire available deviation, since $\log p,\log q\ge1$,
or would require a negative valuation.

Write $O(m)=(2-m/30)_+$ and assign each retained type the loss pair
$$
  (A_i,C_i)=
  \begin{cases}
    (M(g_0),O(f+g_0))&\text{at }p,\\
    (O(e+k_0),M(e))&\text{at }q.
  \end{cases}
$$
Replacing $g$ by $g_0$ can only increase the permitted losses.
Replacing $k$ by $k_0$ may cost $(k_0-k)/30$ in the first
inequality. This costs at most $E_q/30<H(R)/30$ in total.
All indices above $K$ have $O=0$ since $f+g>2f$ for $f>0$
and $e+k>2e-H(17)$, with $H(17)<6$. Their measured losses
sum to at most $\tau T$ on each side, where
$\tau=1.175/(K+1)^2$, since $g\ge f$, $\log a<T$, and
$\log\delta=T$.

There are three choices of scaling. In the ordinary case let
$\lambda=s=1$. For a left or right endpoint $r_0$ let
$\lambda=|t-r_0|$, $s=R-L$. Let $x_i$ denote $\lambda$ times
the sum of logs of primes in the retained type, and $Z=\lambda T$.
The deviation coefficients $d_i$ are given by the table below.
$$
\begin{array}{c|cc}
 & p & q \\ \hline
\text{ordinary} & g_0-Rf & Le-k_0\\
 r_0=L & (g_0-Rf)/s & (Re-k_0)/s\\
 r_0=R & (g_0-Lf)/s & (Le-k_0)/s
\end{array}
$$
Thus $\lambda d_i\le g-tf$ or $\lambda d_i\le te-k$.
For instance when $r_0=L$ use
$(te-k_0)/(t-L)=e+(Le-k_0)/(t-L)\ge (Re-k_0)/(R-L)$.
The other endpoint follows by interchanging the two types.

With $F_0=7.9+(59/30)\log\Delta$, each solution supplies
nonnegative variables satisfying
$$
\begin{aligned}
 \sum_{i\ {\rm at}\ p} f x_i&\le Z,\quad \sum_{i\ {\rm at}\ q} e x_i\le Z,\quad \sum_i d_i x_i\le H(R),\\
 (.234L-.1-\tau)Z-\sum_i A_i x_i&\le
 s(F_0+.34+H(R)/30),\\
 (.234-.1R-\tau)Z-\sum_i C_i x_i&\le
 s(F_0+.1\log R).
\end{aligned}
$$
Indeed the first three statements follow by the two log masses
and total deviation. For the last two, multiply (S) by $\lambda\le s$
and apply the preceding loss estimates with the adverse endpoints
$L$ and $R$ on the left sides.

For $u,v>0$ with $u\equiv vw\pmod\Delta$, write
$W_{u,v}=(n/Q)^\Delta$ in lowest terms. The two valuations
are divisible by $\Delta$, and the logarithm of the denominator of
$W_{u,v}$ is
$$
 \Delta\log Q=\sum_{p\mid d}(uf-vg)_+\log p
             +\sum_{q\mid\delta}(vk-ue)_+\log q.
$$
In the ordinary case start with $\max(u-vL,vR-u)Z$ as an upper
bound. If $u\ge vR$ add on the retained $p$ columns
$((uf-vg_0)_+-(u-vL)f)x_i$. If $u\le vL$ add on the retained
$q$ columns $((vk_0-ue)_+-(vR-u)e)x_i$. These deductions
replace the mass bound by the bound for that prime. If $L<u/v<R$
retain the original bound since only one side contributes for fixed
$t$. For scaling at an endpoint require $u=vr_0$.
Here $vZ$ is an upper bound. At $r_0=L$ subtract $v\sum_{i\ {\rm at}\ q} e_i x_i$,
and at $r_0=R$ subtract $v\sum_{i\ {\rm at}\ p} f_i x_i$, since all these
retained types have zero contribution to that denominator. Here
$e_i,f_i$ are the indices of the indicated types.

\subsection*{A hand calculation near the lower endpoint}
The first row of the certificate treats $\Delta=1$ and
$1<t<73/72$. Here is a short check by hand with a slightly weaker
denominator bound. Put $\lambda=t-1$, and write $Q$ for the
reduced denominator of $W_{1,1}$. Let
$Y=\sum_{\ell\le72}\ell\log q$, over primes of $\delta$.
For these primes $k<t\ell$ gives $k\le\ell$. They contribute nothing
to $Q$, and $\lambda Y\le E_q$. In particular
$\log Q\le\lambda(T-Y)$.

In the second inequality of (S), a prime of $d$ with positive
$O(f+g)$ must have $f\le29$. Then $g-tf\ge1-29/72$,
so the total loss at these primes is at most $3.4 E_p$.
On the other side the loss is at most
$.670Y+(1.175/73^2)T$. Since
$.234-.1(73/72)-1.175/73^2>.132$, we get
$$
 \begin{aligned}
 .132\log Q
 &\le\lambda(7.91+3.4 E_p)+.538\lambda Y\\
 &\le 7.91/72+.538 H(73/72)<1.32 .
 \end{aligned}
$$
Thus $Q<1024$. Yet
$$
       4<W_{1,1}<4+(t-1)^2/t<4+\frac{1}{72\cdot73},
$$
which would force $Q>72\cdot73$. This illustrates why the
method can handle ratios arbitrarily close to $1$ with no upper
bound for $\delta$.

\subsection*{Verification by integer arithmetic}
Put $P=2^{42}$, $S=2^{28}$. Multiply the five inequalities by $P$,
rounding left coefficients down and right sides up. Round upper
bounds on $\Delta\log Q$ coefficientwise up at the same precision.
For each rational direction $i$ use an integer weight $w_i>0$.
Let $G$ be the sum of these rounded bounds weighted by $w_i$.
Take a nonnegative integer combination of the five inequalities
whose left coefficients dominate those of $G$ in all prime columns.
Let $b$ be its right side, and let $r$ be the coefficient of $Z$
in $G$ minus that in the combination. Then
$$
 P\Delta\sum_i w_i\log Q_i\le G\le b+r Z.
$$
The same test with $G=0$, $r<0$, and $-r c\ge b S$
certifies $Z\le c/S$. Therefore if integers $n_i\ge0$ on a
nonempty sublist satisfy
$$
 b S+\max(r,0)c\le P\Delta\sum_{i\ \text{on sublist}} w_i n_i,
$$
at least one direction on that sublist has $\log Q_i\le n_i/S$,
since omitted logarithms are nonnegative. This is a disjunction
of upper bounds. The bound on $T$ passed to the final search
always comes from the ordinary scaling alone, and is omitted when
no such bound was certified.

\subsection*{Verification of the covering}
The companion file \texttt{cover.jsonl.gz} lists rational endpoints,
the cutoff, the residue, and the multipliers and thresholds for the
preceding tests. The program \proofcheck\ enumerates the odd gaps,
unit intervals and admissible residues independently. It checks every
omission by the coarse bound and verifies that every remaining
partition has consecutive rational endpoints and covers its unit
interval. It checks the endpoint denominators and the inequalities
for $g_0,k_0$. Thus it does not assume the correctness of the
procedure that proposed the partition.

For logarithms in this check one can always round from above.
Start with $x\ge1$, normalize it to $[1,2)$, then square and
renormalize $42$ times. Work to $124$ fractional bits and round
up at each operation. If $j$ is the resulting integer part of the
scaled logarithm, $(j+1)/2^{42}$ is an upper bound for the original
logarithm. This follows inductively by retaining the removed powers
of two. The checker rounds the coefficient bounds in the direction
of relaxation, including the cost of the tail.

In the supplied certificate the coarse test omits $5\,704$ unit
intervals counted with their residues. There are $24\,604$ subintervals
in the other partitions. Of these $21\,133$ are excluded by their
certified upper bounds for $T$. The remaining $3\,471$ include $704$
using endpoint scaling. There are $597$ certificates using more
than one direction.

For a threshold $n_i$ in a retained direction take
$$
     Q_{\max}=\left\lfloor 2^{\lceil256n_i/S\rceil/256}\right\rfloor .
$$
An integer power comparison finds this floor. The output consists of
rows $(L,R,\Delta,u,v,T_*,Q_{\max})$ with the two endpoints given
as numerator and denominator. The value $T_*=0$ means that no
upper bound for $T$ was used. All finite bounds $T_*$ are rounded
up. The verifier needs only Python's standard library.
The separate generator \texttt{Ko\_Cells.py} uses floating point to
choose multipliers and directions. None of its numerical decisions
is required as an input theorem.

\section{Eliminating the remaining fractions}\label{last}
We explain the last program \finalcheck. Fix one row and set
$s=u/v$. In this section write
$$
 W_{u,v}=\left(\frac{n}{q}\right)^\Delta=\frac{N}{Q},\qquad
 (n,q)=1,\quad N=n^\Delta,\quad Q=q^\Delta .
$$
Every putative solution is covered by at least one row for which
$q\le Q_{\max}$. The integer bounds in every row satisfy
$1\le u\le2000$, $1\le v\le500$ and $Q_{\max}<10^8$.
In fact the largest $u,v,Q_{\max}$ in the file are respectively
$26,21,362\,783$.

\subsection*{Enumerating the first rational}
Since
$$
 \frac{d}{dz}\ln F_{u,v}(z)=\frac{vz-u}{z(1+z)},
$$
the extrema on $[L,R]$ occur at the endpoints or at the minimum
$s$ if present. For each relevant value $z=i/j$, compute
$$
   \left\lfloor 2^{96} F_{u,v}(i/j)^{1/\Delta}\right\rfloor
   =\left\lfloor\sqrt[\Delta]{\left\lfloor
      \frac{2^{96\Delta}(i+j)^{u+v}}{i^u j^v}
                         \right\rfloor}\right\rfloor .
$$
Subtract one from the least floor and add one to the largest
endpoint floor. Dividing by $2^{96}$ gives a strict lower bound
and an upper bound for $n/q$. Indeed the program checks that the
upper endpoint is less than $2^{62}$. The multiplicative
correction $(1-\rho)^{v/\Delta}$ changes the value by at most
$2^{62}v\rho<2^{-96}$. Enumerate every reduced fraction in these
bounds with $1\le q\le Q_{\max}$.

If $u=v$, we have $W_{u,v}=(C^2/(AB))^v>4^v$. For $u\ne v$
we claim that $W_{u,v}=F_{u,v}(s)$ is impossible. Write $s=i/j$
in lowest terms. Then $F_{u,v}(s)$ has reduced denominator $i^u j^v>1$.
Consequently (B4) gives $1\le |vt-u|T$.
On the other hand, with $M_0=\max(s,t)\le2000$, integration gives
$$
 \frac{(t-s)^2}{2M_0(1+M_0)}
 \le\frac1v \ln\frac{F_{u,v}(t)}{F_{u,v}(s)}
 =-\ln(1-\rho)\le2\rho .
$$
By (B3), $H(t)<6$ and $B>2^{384}$,
$$
 \rho<49\min(2^{-384},2^{6-2T}).
$$
For $T\le195$ use the first bound, and for $T\ge195$ use the
decrease of $T2^{-T}$. Thus $|vt-u|T<1$, a contradiction.
The program stops for review if a value strictly below the
minimum occurs with $u\ne v$. None occurs in the given run.

\subsection*{An enclosure and an additional height bound}
As in (B6), work on both increasing branches, taking
$(X,i,j)=(t,u,v)$ for $t>s$ and $(1/t,v,u)$ for $t<s$.
Equality $t=s$ would require a value strictly below the minimum.
Let $r_*$ be the upper endpoint in $X$. If $jr_*\le i$ or
$F_{i,j}(r_*)\le N/Q$ the branch is impossible.
Otherwise let $\xi>i/j$ solve $F_{i,j}(\xi)=N/Q$.
At precision $p_0$ set $P=2^{p_0}$ and find an integer $x_0$
with
$$
       i/j<x_0/P\le\xi\le(x_0+6)/P .
$$
For $i=j=1$ the quadratic formula with a floored square root gives
this enclosure. In all other cases integer comparisons certify it
after a numerical initial guess and integer Newton steps.
We have $\xi<X$ and hence
$$
  0<X-x_0/P\le \frac6P+
       \frac{2v\rho\,r_*(1+r_*)}{jx_0/P-i}. \num{E}
$$
At $p_0=100$ the right side is at most $7/P$, since
$j x_0-iP\ge1$, $\rho<2^{-370}$ and $2vr_*(1+r_*)<2^{61}$.
Inverting the interval if needed gives an enclosure of $t$.
It must intersect the original interval.

If this enclosure gives $|vt-u|\ge m_0>0$, then
$$
              T\le 1+\frac{\log N}{m_0}.
$$
Indeed when $t>s$ each $p\mid a$ occurs in $N$ to exponent
at least $m_0 f$, and $\log a>T-1$. When $t<s$ each
$q'\mid\delta$ occurs to exponent at least $m_0\nu_{q'}(\delta)$.
Use the bit length of $N$ in place of $\log N$ and round upwards.
We may take the smaller of this bound and any previous bound.
Call the resulting integer bound $T_*$ again. Reject the candidate
if $(1+R)T_*\le384$. The next two tests are used only with a
certified finite bound. If a branch needs such a bound and none
is available the check reports a failure.

\subsection*{Testing a second rational}
Choose a second positive pair $(a_1,b_1)$.
No congruence is imposed on it.
By (B4), the denominator of
$$
      W'=F_{a_1,b_1}(t)(1-\rho)^{b_1}
$$
is at most $2^k$, where $k$ is any integer upper bound for
$|b_1t-a_1|T$. Such a bound is computed from the endpoints
and $T_*$, using either the original or the refined interval.

Use $p_0=100$ or $350$, with an integer $e_0\ge6$ such that
$X\in[x_0/P,(x_0+e_0)/P]$ by (E). For $350$ bits the program
uses $\rho<2^{-370}$ directly in (E).
Let $F_*$ be the second function in the $X$ coordinate, interchanging
the exponents if necessary, and put $w_*=F_*(x_0/P)$ and
$M_1=a_1+b_1$. Require
$x_0/P>1/20$ and $100 M_1 e_0\le P$.
The absolute logarithmic derivative of $F_*$ is at most $20M_1$
along the interval, so
$$
 |\ln(W'/w_*)|\le 20M_1e_0/P+2b_1\rho
      \le 21M_1 e_0/P,\qquad
 |W'-w_*|\le 48w_* M_1 e_0/P .
$$
Write $w_*=A_*/B_*$ and use $w_*<2^b$ with $b$ the difference of
their bit lengths plus one. For an integer $r$ with
$k+1<r\le p_0-b$ put
$$
 c=\lfloor 2^r w_*\rfloor,\qquad
 E=1+\left\lceil 48M_1e_0/2^{p_0-r-b}\right\rceil .
$$
A necessary condition for $W'$ is the existence of integers $j',i'$
with
$$
      1\le j'\le2^k,\qquad |j'c-i'2^r|\le 2^k E .
$$
Compute Euclidean remainders for $2^r$ and $c\bmod 2^r$, with
corresponding denominators initialized at $0,1$. If the next
denominator exceeds $2^k$ while the current remainder exceeds
$2^k E$, no such fraction exists. This is the best approximation
property of convergents of the second kind \cite{CF}.
It also follows from the unimodular basis of two consecutive
convergents, whose errors have opposite signs. In this basis a
positive denominator below the next one either uses only the
current vector or uses coefficients of opposite signs, so its
absolute error is at least the current one.
The machine-word implementation is used only for $r\le62$ and
when the tolerance fits. All convergent denominators are at most
$2^r$. Larger tests use multiple-precision integers.

There is also an optional integer check of every exclusion by the
second rational. Put $m=2^r$, $N_0=2^k$, $a_0=c\bmod m$ and
$\epsilon=N_0E$. Count the possible pairs in the necessary window by
$$
 \sum_{j'=1}^{N_0}
 \left(
 \left\lfloor\frac{a_0 j'+\epsilon}{m}\right\rfloor
 -\left\lfloor\frac{a_0 j'-\epsilon-1}{m}\right\rfloor
 \right).
$$
The value must be zero on every such rejection.
The two floor sums can be computed by dividing out the integer
parts of the slope and intercept, then interchanging the coordinates
of the lattice points below the resulting line. Explicitly, put
$S(n,m,a,b)=\sum_{i=0}^{n-1}\lfloor(ai+b)/m\rfloor$.
For $0<a<m$ and $0\le b<m$, write $an+b=hm+r$ with $0\le r<m$.
Counting by the positive integer heights $1,\ldots,h$ gives
$S(n,m,a,b)=S(h,a,m,r)$. An intercept may be shifted by $m$
at the cost of adding $n$. This test uses no continued fraction
approximation theorem.

\subsection*{One local obstruction}
One branch left by the second test has $\Delta=1$,
$(u,v)=(21,19)$, $T\le285$ and
$$
       W_{21,19}=1045866961699=7\cdot149409565957 .
$$
Trial division up to its square root verifies that
$p=149409565957>2^{37}$ is prime. Its exponent in $W_{21,19}$ is one.
If $p\mid d$ we have $19g-21f=1$, so $f\equiv9\pmod{19}$.
If $p\mid\delta$ we have $21\ell-19k=1$, so
$\ell\equiv10\pmod{19}$. These possibilities exhaust the support of
$W_{21,19}$. In either case $\delta\ge p^9>2^{333}$, a contradiction.

\subsection*{The last continued fraction test}
For the remaining branches write $X=P'/Y'$ in lowest terms,
so $Y'=h$ or $a$, respectively. By (B3), or directly from
$B>ha^t\ge h^{1+t}$, we obtain
$$
 \rho (Y')^2
  \le\Delta\chi\, 2^{-n_0},\qquad
 n_0=\left\lfloor\frac{384(L-1)}{1+L}\right\rfloor ,
 \qquad
 \chi=\begin{cases}1&X=t,\\ R^2&X=1/t.\end{cases}
$$
Use precision $p_0=2T_*+72$ in (E). Since $Y'<2^{T_*}$, we have
$$
 0<(Y')^2(X-x_0/P)
  \le 6\cdot2^{-72}+
       \frac{2v\,r_*(1+r_*)\Delta\chi\,2^{-n_0}}{jx_0/P-i}.
$$
The program checks that the fraction on the right is at most
$2^{-k-1}$ for some $4\le k\le64$. Hence the left side is
strictly less than $2^{-k}$. By Legendre's criterion $P'/Y'$
must be a convergent of $x_0/P$. To see this, put $\alpha=x_0/P$
and choose the last convergent $p/q$ of $\alpha$ with $q\le Y'$.
The best approximation property just proved gives
$|q\alpha-p|\le|Y'\alpha-P'|$, also valid if $p/q=\alpha$.
Therefore
$$
 |qP'-pY'|\le (q+Y')|Y'\alpha-P'|<1,
$$
so the two fractions agree. For a nonfinal convergent, with preceding
denominator $q_-$ (initially zero) and next complete quotient $\beta$
of integer part $a'$, the determinant identity gives
$q^2|\alpha-p/q|=1/(\beta+q_-/q)\ge1/(a'+2)$. The program checks that every relevant $a'$ is at
most $2^k-2$, and that the final exact fraction is not reached
at a denominator below $2^{T_*}$. This contradicts the strict
upper bound. Any unsuccessful test of these conditions is reported
as unresolved.

\subsection*{Conclusion of the proof}
The covering verifier produces $4\,111$ rows. Across them the final
program tries $63\,017\,375$ denominators and enumerates $152\,612\,491$
reduced fractions, counting repeated appearances in different rows.
Of the two-direction checks, $152\,413\,165$ branches are excluded
at the first precision and $192\,683$ at the second. One branch uses
the local obstruction and $6\,430$ use the last continued fraction
test, for which the largest bound $T_*$ is $28\,396$. These are counts
of branches, so the totals need not add to the number of fractions.
Endpoints, minima and bounds on $T$ are tested separately.

The computations leave no unresolved case. Sections~\ref{denom}
and \ref{size} excluded all exceptions with $B\le2^{384}$.
The comparison gave (S) for all larger ones, which were exhausted
in Sections~\ref{apply}--\ref{last}. This proves
Theorem~\ref{classification} subject to the stated comparison.
\hfill$\square$

\section{A second check of the last branches}\label{grid}
We give an alternative to the last continued fraction test.
It uses only the recorded row, the rational number and the choice
of branch. In particular it is independent of the improved upper
bound $T_*$ and the high-precision enclosures used for that test.
The program \texttt{Ko\_GridAudit.py} first verifies that all
$6\,430$ branches in question have $\Delta=1$ and $s=L<t$.
For such a branch write $N/Q$ for $W_{u,v}$ and let
$\xi\in(s,R)$ be the increasing root of $F_{u,v}(\xi)=N/Q$.
We shall use $a/t=h\in\mathbb Z$.

Put $S=2^{96}$. By bisection with integer comparisons find
$z=\lfloor S\xi\rfloor$, and put $m=vz-uS$. Check
$$
       m>0,\qquad  2v R(1+R)S<2^{16}m.
$$
As in (B6), these imply
$$
 0<t-\xi<2^{16}/B<1/S,\qquad
 \frac{m}{S}<vt-u<\frac{m+2v}{S}.
$$
Define the two integers
$$
  K=\prod_{p^e\parallel N}p^{\lfloor eS/m\rfloor},\qquad
  J_0=\prod_{q^e\parallel Q}q^{\lceil eS/(m+2v)\rceil}.
$$
Then $a\mid K$ and $J_0\mid\delta$. Indeed, each $p\mid a$
contributes $vg-uf\ge(vt-u)f>0$ to the numerator exponent.
Each $q\mid Q$ belongs to $\delta$ and its denominator exponent
is $vk-u\ell<(vt-u)\ell$.

By (B3) and $H(t)<6$ we have $B>2^{b_0}$, where
$$
 b_0=\max\{384,\lfloor(1+L)\lfloor\log J_0\rfloor\rfloor-6\}.
$$
In $6\,428$ cases $K<2^{b_0-192}$. For these take $A_0=K$,
so $A_0/t\in\mathbb Z$ and $A_0/B<2^{-192}$. For the remaining
two cases take $A_0=a$. Again $A_0/t\in\mathbb Z$ and
$A_0/B<2^{-192}$ since $a<\delta<\sqrt B$ by
Proposition~\ref{basic}. We must therefore have
$$
 \operatorname{dist}(A_0/\xi,\mathbb Z)
  \le A_0|1/\xi-1/t|< 2^{16} A_0/B<2^{-176}.
$$

Here are the exact tests. Set $D_0=2^{200}K$. For
$c=\lfloor D_0/\xi\rfloor$, check $0<c<c+1<vD_0/u$ and
$$
  G(c)\ge0>G(c+1),\qquad
  G(j)=Q(D_0+j)^{u+v}-N D_0^u j^v .
$$
These comparisons certify $c$ since $F_{u,v}(D_0/j)$ decreases
on this interval. For $A_0=K/d_0$, put $M_0=2^{200}d_0$ and
let $r$ be the least residue of $c$ modulo $M_0$.
The program verifies
$$
              \min(r,M_0-r-1)>2^{30}d_0.
$$
This implies $\operatorname{dist}(A_0/\xi,\mathbb Z)>2^{-170}$,
a contradiction. Take $d_0=1$ in the first group. In the remaining
two cases $(u,v,N,Q)=(4,3,4051,34)$ and $(7,4,13533,10)$,
run over \emph{all} divisors $d_0$ of $K$. In these two cases
the integers are as follows.
$$
\begin{array}{c|rrr}
 (u,v)&K& J_0&\#\{d_0:d_0\mid K\}\\ \hline
 (4,3)&4051^{173}&34^{174}&174\\
 (7,4)&(3\cdot 13\cdot347)^{119}&10^{120}&1\,728\,000
\end{array}
$$
All $1\,728\,174$ comparisons for these two cases succeed.
The $6\,428$ single comparisons belong to $(u,v)=(2,1),(3,2),(5,3)$
with multiplicities $42,6\,371,15$, respectively.

\section{Verification and dependencies}\label{verify}
The companion archive \texttt{Ko\_Verification.zip} contains the
following sources and a script for a complete run.
\begin{itemize}[leftmargin=1.7em,itemsep=.25em]
\item \arith\ checks the denominator and size bounds.
\item \texttt{Ko\_Constants.py} checks the real inequalities for
the spectral estimate using rational enclosures.
\item \largecheck\ checks the possible support of the large-gap cases.
\item \proofcheck\ checks the partition and every linear combination
in \texttt{cover.jsonl.gz}, then produces the input to \finalcheck.
\item \finalcheck\ performs the last rational and continued fraction tests.
\end{itemize}
Use a 64-bit GNU/Linux system with 64-bit \texttt{long}, GNU C++17,
OpenMP, GMP with its C++ interface, and Python 3.11 or later.
Assertions must remain enabled. The script stops on a failed check.
Its reference output is included. Rebuilding the covering with
the optional generator requires NumPy and SciPy. The verification
does not require either package. A second optional checker,
\texttt{Ko\_FractionAudit.py}, recomputes the linear combinations
with rational coefficients and bounds logarithms separately.

For the supplied rows the maximal endpoint denominator is $32\,640$
and the largest positive initial $T_*$ is $31\,269$.
Of the $4\,111$ rows, $226$ enter the search without any upper
bound on $T$. The secondary floor-sum check can be enabled with
\texttt{CROSSCHECK=1}. It also repeats the root endpoint comparisons
by direct substitution. With \texttt{GRID\_AUDIT=1} the final program
passes the last branches to the separate check of Section~\ref{grid}.
The option \texttt{SANITIZE=1} enables
undefined-behavior checks.

As a check on enumeration, \texttt{Ko\_Counts.py} uses M\"obius
inversion. For the dyadic bounds $(l'/2^{96},r'/2^{96}]$ of a row
it computes the number of reduced fractions as
$$
 \sum_{d\le Q_{\max}}\mu(d)\sum_{j\le Q_{\max}/d}
 \left(\left\lfloor\frac{jr'}{2^{96}}\right\rfloor-
       \left\lfloor\frac{jl'}{2^{96}}\right\rfloor\right).
$$
Here $\mu$ is the M\"obius function. The formula follows by grouping
pairs with a common divisor $d$. The result agrees with the
denominator loop for every row, the largest containing
$2\,266\,541$ reduced fractions.

The computer calculations check the finite consequences of the
displayed inequalities. In particular they do not check the
spectral comparison itself. Section~\ref{spectral} and the
translation of the inequalities into the supplied programs are
the principal points for independent review.

\end{document}